\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,margin=1.16in]{geometry}
\usepackage{xcolor,needspace}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\cL}{\mathcal L}

\title[The Baker--Montgomery conjecture for Fekete polynomials]{On the Baker--Montgomery conjecture\\for Fekete polynomials}
\author{Morley Davidson}
\date{November 28, 2026}
\hypersetup{pdftitle={On the Baker--Montgomery conjecture for Fekete polynomials},pdfauthor={Morley Davidson}}
\begin{document}
\begin{abstract}
For an odd prime $p$, let $N_p$ count the zeros in $(0,1)$ of the Fekete polynomial $f_p(z)=\sum_{n=1}^{p-1}(\frac np)z^n$. We prove that $N_p/\log\log p\to\infty$ along a set of primes of relative density one, and establish the analogous result for fundamental discriminants. Both conclusions hold for sign-changing zeros alone. These results contradict the upper bound in the Baker--Montgomery conjecture for Fekete polynomials (Conjecture~1.1 of Klurman, Lamzouri and Munsch) and the scale suggested for primes by Conrey, Granville, Poonen and Soundararajan. The proof uses the variation-diminishing property of the Mellin transform, a Gaussian limit for logarithms of ratios of quadratic $L$-functions, and Post--Widder inversion. We give two arithmetic arguments, one using the Dirichlet generalized Riemann hypothesis and one using classical estimates.
\end{abstract}
\maketitle

\section{Introduction}
The distribution of zeros of polynomials with arithmetically prescribed coefficients is a classical problem at the intersection of number theory and analysis. A classical example is the Fekete polynomial
\[
 f_p(z)=\sum_{n=1}^{p-1}\left(\frac np\right)z^n,
\]
where $p$ is an odd prime and $(\frac{\cdot}{p})$ is the Legendre symbol. The connection with quadratic $L$-functions is furnished by Dirichlet's integral representation
\begin{equation}\label{eq:dirichlet}
 \Gamma(s)L(s,\chi_p)=\int_0^1\frac{f_p(x)}{1-x^p}(-\log x)^{s-1}\,\frac{dx}{x},\qquad \Re s>0,
\end{equation}
where $\chi_p(n)=(\frac np)$. Since $f_p(x)>0$ for sufficiently small positive $x$, the absence of zeros in $(0,1)$ would imply positivity of $L(s,\chi_p)$ for real $s>0$. Fekete conjectured that $f_p$ is positive on $(0,1)$ for every odd prime $p$. P\'olya \cite{Polya} found counterexamples for infinitely many primes, including $p=67$. In 1935 Chowla \cite{Chowla} asked whether, for every real nonprincipal character, some iterate of its partial sums is everywhere nonnegative. For each such character this condition is equivalent to positivity of its Fekete polynomial on $(0,1)$ \cite[Proposition~1.1]{Louboutin}. Heilbronn \cite{Heilbronn} disproved Chowla's hypothesis. In another direction, Montgomery \cite{Mont} studied the maximum modulus of $f_p$ on the unit circle, and Conrey, Granville, Poonen and Soundararajan \cite{CGPS} proved that the number of zeros on the unit circle is asymptotic to $\kappa_0 p$. Their numerical bounds for the limiting constant were
\[
 0.500668<\kappa_0<0.500813.
\]

The real interval $(0,1)$ presents a rather different problem. Baker and Montgomery \cite{BM} proved in 1990 that the number of zeros there tends to infinity for almost all fundamental discriminants. Write $N_D$ for the number of zeros in $(0,1)$ of the Fekete polynomial attached to $D$. Klurman, Lamzouri and Munsch \cite[Conjecture~1.1]{KLM} formulate the Baker--Montgomery conjecture for these polynomials as the assertion that, for almost all fundamental discriminants $D$,
\[
 N_D\asymp\log\log |D|.
\]
The corresponding conjectural scale for prime conductors was noted by Conrey, Granville, Poonen and Soundararajan \cite[p.~866]{CGPS}.

Substantial quantitative progress was made by Klurman, Lamzouri and Munsch \cite[Theorem 1.2]{KLM}, who obtained a lower bound of order $\log_2 D/\log_4 D$ for almost all positive fundamental discriminants, with the zeros localized in a short interval near $1$. Here $\log_j$ denotes the $j$-fold iterate of the natural logarithm. On the other hand, the polynomial estimate of Borwein, Erd\'elyi and K\'os \cite{BEK} gives an upper bound of order $\sqrt{|D|}$ (apply it after removing the factor $z$); \cite[Theorem 1.10]{KLM} reduced the exponent to $1/4+o(1)$ for a family of size $\gg X^{1-o(1)}$ among positive discriminants up to $X$.

Writing $\chi_D$ for the quadratic character attached to $D$, Baker and Montgomery \cite[p.~24]{BM} suggested that for most quadratic discriminants $D$ the number of strict sign changes of $L'(s,\chi_D)$ in $(1/2,1)$ is of order $\log\log|D|$. Lamzouri and Nath \cite[Conjecture~1.1]{LN} formulate a related prediction for the number of real zeros on $[1/2,1]$ for almost all fundamental discriminants. An interior zero of even order contributes to the latter count without a change of sign. Their Theorem~1.2 gives the upper bound $O(\log_2 X\,\log_3 X)$ on $[1/2,1]$ for $D=8m$ with $m$ odd and squarefree and $X/2\le m\le X$, apart from $O(X\log_3 X/\sqrt{\log_2 X})$ exceptions. More recently, Han \cite{Han} reported density-one asymptotics for these derivative zeros, using a related limiting Gaussian process. Our concern here is the conjecture for the polynomials themselves.

We show that the conjectured upper order fails. Write $N_p^{\mathrm{sc}}$ for the number of distinct zeros of $f_p$ in $(0,1)$ at which the polynomial changes sign.
\begin{theorem}\label{thm:prime}
 For each fixed $A>0$,
 \[
 \#\{p\le X:\ p\text{ odd prime},\ N_p^{\mathrm{sc}}<A\log\log p\}=o(\pi(X)).
 \]
 The same holds separately for primes in each odd residue class modulo four. In particular, there is a set of primes of relative density one along which
 \[
 \frac{N_p^{\mathrm{sc}}}{\log\log p}\longrightarrow\infty.
 \]
\end{theorem}

The more general family is indexed by nontrivial fundamental discriminants $D$, with $q=|D|$, $\chi_D(n)=(D/n)$ the Kronecker symbol, and $f_D(z)=\sum_{n=1}^{q-1}\chi_D(n)z^n$. Denote by $N_D^{\mathrm{sc}}$ the corresponding number of distinct sign-changing zeros. For primes the two definitions coincide upon taking $D=(-1)^{(p-1)/2}p$.
\begin{theorem}\label{thm:main}
 For each fixed $A>0$,
 \begin{equation}\label{eq:main}
 \#\{D:1<|D|\le X,\ D\text{ fundamental},\ N_D^{\mathrm{sc}}<A\log\log|D|\}=o(X).
 \end{equation}
 Consequently, on a set of fundamental discriminants of relative density one, $N_D^{\mathrm{sc}}/\log\log|D|\to\infty$.
\end{theorem}
Since $N_D\ge N_D^{\mathrm{sc}}$, taking $A>C$ in \eqref{eq:main} rules out $N_D\le C\log\log|D|$ on a set of fundamental discriminants of relative density one, for every fixed $C>0$. This contradicts the upper bound in \cite[Conjecture~1.1]{KLM}. Theorem~\ref{thm:prime} gives the corresponding contradiction for the prime-conductor prediction in \cite[p.~866]{CGPS}.

The principal observation is that the same variation-diminishing bound holds for the Mellin transform and all its even derivatives. The additional oscillations revealed by increasing the derivative order enable us to pass beyond the conjectured doubly logarithmic scale. After explaining the heuristic in Section~\ref{sec:heuristic}, we establish the sign-variation inequality in Section~\ref{sec:variation} and the requisite oscillation property of the Gaussian model in Section~\ref{sec:model}. Section~\ref{sec:arithmetic} treats the prime conductors, using Alp\"oge's recent proof of Dirichlet GRH \cite{Alpoge,Rubinstein}, and Section~\ref{sec:general} extends the argument to all fundamental discriminants. In Section~\ref{sec:classical} we give the alternative arithmetic comparison using only classical zero-density and zero-free-region estimates. All logarithms are natural.

\section*{Use of generative AI}
OpenAI's ChatGPT was used extensively in the development of this work, including mathematical exploration, formulation and refinement of proofs, literature research, and drafting and revision of the manuscript. The author assumes full responsibility for the mathematical correctness, originality, references, and final contents of this article.

\section{Heuristic motivation}\label{sec:heuristic}
The scale $\log\log p$ arises naturally when one studies quadratic $L$-functions just to the right of the central point. A window of the form
\[
 (\log p)^{-\beta}\le s-\tfrac12\le (\log p)^{-\alpha},\qquad 0<\alpha<\beta<1,
\]
contains $\asymp\log\log p$ disjoint intervals on a geometric mesh. An oscillation argument yielding a bounded positive number of sign changes per interval therefore leads to the conjectured scale. We shall see, however, that there is a way of detecting an arbitrarily large number of sign changes on a positive proportion of these same intervals.

Put $H_p(s)=\Gamma(s)L(s,\chi_p)$. Differentiating \eqref{eq:dirichlet} an even number $m$ of times multiplies its integrand by the nonnegative factor $(\log(-\log x))^m$. The variation-diminishing property of the Mellin transform then gives
\begin{equation}\label{eq:heur-variation}
 N_p^{\mathrm{sc}}\ge \#\{s\in(1/2,1):H_p^{(m)}(s)=0\},\qquad m\text{ even},
\end{equation}
with distinct zeros counted. Thus the derivative order may be increased without weakening the upper bound supplied by the number of sign changes of the original polynomial. The method of Klurman, Lamzouri and Munsch already exploits the oscillation of $L'(s,\chi_D)$ near the central point (see \cite[Theorem 1.8 and Section 7]{KLM}). The even derivatives in \eqref{eq:heur-variation} offer a way of increasing the number of oscillations detected on each scale.

To see why the derivative order matters, consider a small scale $a>0$ and write $s=1/2+ar$. The Euler product suggests the approximation
\[
 \log\frac{H_p(1/2+ar)}{H_p(1/2+a)}
 \approx -\tfrac12\log r+\sum_{\ell\ \mathrm{prime}}\frac{\chi_p(\ell)}{\sqrt\ell}(\ell^{-ar}-\ell^{-a}).
\]
The deterministic term is the contribution of prime squares. If the character values at primes are modeled by independent symmetric signs, the remaining sum tends to a centered Gaussian process as $a\to0$. The prime number theorem gives the limiting model
\begin{equation}\label{eq:heur-model}
 R(r)=r^{-1/2}\exp\left\{\int_0^\infty\frac{e^{-rt}-e^{-t}}{\sqrt t}\,dW(t)\right\},
\end{equation}
where $W$ denotes white noise. In particular, the law of this ratio is independent of the scale $a$, and ratios from widely separated scales become nearly independent.

The crucial feature of $R$ is revealed by regarding it as a Laplace transform, say $R=\mathcal L v$. The factor $r^{-1/2}$ is the Laplace transform of $t^{-1/2}/\sqrt\pi$, and exponentiation of the white-noise integral corresponds, formally, to convolution. One expects the inverse distribution $v$ to have oscillations on arbitrarily small intervals: the noise from a new interval is convolved with the singular contribution from the origin. In fact we shall prove that $v$ has neither sign on any interval of positive length.

Why should this produce more zeros as $m$ increases? The Post--Widder inversion formula uses $(-1)^m R^{(m)}(m/t)$, with a positive normalization. Its kernel is proportional to $u^m e^{-mu/t}$, concentrated near $u=t$ with relative width of order $m^{-1/2}$. Higher derivatives therefore resolve progressively finer features of the inverse Laplace distribution. If $v$ has both signs in every interval, the normalized derivatives must exhibit arbitrarily many alternations on a fixed interval of $t$ as $m$ grows. By the scale invariance of \eqref{eq:heur-model}, the same should be true of the model derivatives on $1<r<2$.

For any prescribed number $K$ we may accordingly choose a sufficiently large \emph{fixed even} order $m$ so that the model derivative has at least $K$ sign changes on a typical block. Transferring this assertion to $H_p$ and using the separation of distant blocks should give $N_p^{\mathrm{sc}}\gg K\log\log p$, with an absolute implied constant. Since $K$ is arbitrary, the conclusion is that $N_p^{\mathrm{sc}}/\log\log p$ tends to infinity in density. The derivative order is chosen first and thereafter held fixed as the conductor tends to infinity. It is this separation of limits that makes the arithmetic comparison particularly tractable.

\Needspace{7\baselineskip}
\section{Mellin transforms and sign variation}\label{sec:variation}
For $t>0$ put
\[
 g_p(t)=\frac{f_p(e^{-t})}{1-e^{-pt}}=\sum_{n\ge1}\chi_p(n)e^{-nt},\qquad H_p(s)=\Gamma(s)L(s,\chi_p).
\]
The sum of the character over a period is zero. Thus $g_p(t)=O_p(1)$ as $t\downarrow0$, and $g_p(t)=O_p(e^{-t})$ as $t\to\infty$. Equation~\eqref{eq:dirichlet}, first obtained by termwise integration for $\Re s>1$, extends to $\Re s>0$. Differentiation under the integral gives, for $m\ge0$,
\begin{equation}\label{eq:mellin}
 H_p^{(m)}(s)=\int_0^\infty g_p(t)(\log t)^m t^{s-1}\,dt,\qquad s>0.
\end{equation}

\begin{lemma}[Sign variation]\label{lem:variation}
 Let $g$ be a nonzero continuous real function on $(0,\infty)$ with finitely many zeros. Suppose that $\int_0^\infty |g(t)|t^{s-1}\,dt<\infty$ for $s$ in an open interval $I$. If $g$ has $r$ sign changes, then its Mellin transform has at most $r$ distinct real zeros in $I$.
\end{lemma}
\begin{proof}
 Suppose that the transform vanishes at $r+1$ distinct exponents $s_0,\ldots,s_r$. If $t_1<\cdots<t_r$ are the sign-change points of $g$, choose a nonzero linear combination $P(t)=\sum_{i=0}^r c_i t^{s_i-1}$ vanishing at all $t_j$. A nontrivial sum of $r+1$ real exponentials with distinct exponents has at most $r$ real zeros, counted with multiplicity. This follows by induction, dividing by the exponential of least exponent and applying Rolle's theorem to the derivative. Applied to $P(e^u)$, it shows that all the prescribed zeros are simple and that there are no others. Changing the overall sign of $P$ if necessary, $P(t)g(t)\ge0$ everywhere and is positive on some interval. But $\int_0^\infty P(t)g(t)\,dt=0$ by the vanishing of the transform at the $s_i$, a contradiction.
\end{proof}

For even $m$, the factor $(\log t)^m$ introduces no sign changes, and the substitution $x=e^{-t}$ preserves their number. Hence, by \eqref{eq:mellin} and Lemma~\ref{lem:variation},
\begin{equation}\label{eq:variationbound}
 \#\{s\in(1/2,1):H_p^{(m)}(s)=0\}\le N_p^{\mathrm{sc}}
 \qquad(m\text{ even}),
\end{equation}
where distinct zeros are counted. It will suffice to find an even order $m$ for which the left side is typically larger than an arbitrarily prescribed multiple of $\log\log p$.

\section{Oscillation of the Gaussian ratio model}\label{sec:model}
Let $W$ be real white noise on $(0,\infty)$; thus $\int k(t)\,dW(t)$ for real $k\in L^2$ is a centered Gaussian variable of variance $\int k^2$. Integrals of complex kernels are defined by linearity. Consider
\begin{equation}\label{eq:model}
 R(z)=z^{-1/2}\exp\left\{\int_0^\infty\frac{e^{-zt}-e^{-t}}{\sqrt t}\,dW(t)\right\},\qquad \Re z>0,
\end{equation}
with the branch positive on the positive real axis. The kernels are analytic as $L^2$-valued functions, and their local power series give an almost surely analytic version of the integral. In particular, $R(1)=1$ and $R(a)>0$ for $a>0$. By dilation invariance of white noise, for every $a>0$ the process $r\mapsto R(ar)/R(a)$ has the same law as $R(r)$.

We shall establish the following property of this model.
\begin{proposition}\label{prop:oscillation}
 For every positive integer $K$, the probability that $R^{(m)}$ has values of alternating strict sign at $K+1$ ordered points of $(1,2)$ tends to one as $m\to\infty$ through even integers.
\end{proposition}

The proof proceeds in three steps. We first represent $R$ as the Laplace transform of a distribution supported on the nonnegative real axis. A decomposition of the driving white noise then shows that the inverse distribution takes both signs on every open subinterval of $(0,\infty)$. Finally, Post--Widder inversion recovers these local oscillations in the high derivatives of $R$, and dilation invariance brings them back to the fixed interval $(1,2)$.

\subsection{The inverse distribution}
We recall a useful form of Laplace inversion. If $V$ is analytic for $\Re z>0$ and of at most polynomial growth on every closed half-plane $\Re z\ge c>0$, then $V$ is the Laplace transform of a unique distribution $v$ supported in $[0,\infty)$, with $e^{-ct}v$ tempered for every $c>0$. To see this, fix $c_0>0$ and choose $k$ so that $V(z)/(z+1)^k=O_{c_0}((1+|z|)^{-3})$ uniformly on $\Re z\ge c_0$. Its inverse Fourier integral on such a line, multiplied by $e^{ct}$, defines a continuous function independent of the line by Cauchy's theorem. Moving the line to the right shows that the function vanishes for $t<0$. Applying $(d/dt+1)^k$ distributionally gives the desired inverse on $\Re z>c_0$; uniqueness follows by Fourier inversion after exponential damping. The inverses for $c_0\downarrow0$ agree. To obtain temperedness after damping by $e^{-ct}$, use a Fourier line strictly to the left of $c$. If $e^{bz}V(z)$ has the same growth property, its inverse is supported in $[0,\infty)$. Translation by $b$ gives the inverse of $V$ and hence $\operatorname{supp}v\subset[b,\infty)$. Products of such transforms correspond to convolution of their inverses, which is well defined because the supports are bounded below. Indeed the continuous causal functions used in the construction can be convolved first, and the distributional derivatives applied afterwards.

For $b>0$ let
\[
 R_b(z)=z^{-1/2}\exp\left\{\int_0^b\frac{e^{-zt}-e^{-t}}{\sqrt t}\,dW(t)\right\}.
\]
Both $R$ and $R_b$ satisfy the polynomial growth condition almost surely. For $\Re z\ge c>0$, the bound $|e^{-zt}-e^{-t}|\le\min(|z-1|t,2)$ near zero and the exponential decay for large $t$ give a second-moment estimate $\E|R(z)|^2\ll_c(1+|z|)^C$, and the same estimate for $R_b$. Here we have used the exponential moment of a real Gaussian. For a sufficiently large integer $M$, the weighted area integral of $|R(z)|^2(1+|z|)^{-M}$ over $\Re z\ge c/2$ is almost surely finite. The submean inequality on disks of radius $c/4$ then gives a pathwise polynomial bound throughout $\Re z\ge c$. The argument is identical for $R_b$. Taking a countable intersection over positive rational $c,b$ suffices below. Denote the real inverse distributions by $v$ and $v_b$.

Let $U_b$ be the random distribution $\mathbf 1_{(b,\infty)}(t)t^{-1/2}dW(t)$ and put
\[
 C_b=\exp\left\{-\int_b^\infty\frac{e^{-t}}{\sqrt t}\,dW(t)\right\}>0,\qquad Q_b(z)=\cL U_b(z).
\]
The decomposition at $b$ yields $R=C_bR_b e^{Q_b}$. The inverse of $e^{Q_b}-1-Q_b$ is supported in $[2b,\infty)$. In fact $e^{bz}Q_b(z)$ has bounded second moment on $\Re z\ge c$ and $e^{Q_b(z)}$ has bounded second moment there, by the Gaussian integral formula. The preceding weighted-area argument proves polynomial growth for both analytic functions; the identity
\[
 e^{2bz}(e^{Q_b}-1-Q_b)=(e^{bz}Q_b)^2\int_0^1(1-u)e^{uQ_b}\,du
\]
and $|e^{uQ_b}|\le\max(1,|e^{Q_b}|)$ give the asserted support by Laplace inversion. It follows that on $(b,2b)$,
\begin{equation}\label{eq:local}
 C_b^{-1}v=v_b+v_b*U_b.
\end{equation}
Only the noise on $(b,2b)$ enters the convolution on the right. The same support argument applied to the noise on $(d,b)$, $0<d<b$, shows that $v_b$ agrees near the origin, on $(-d,d)$, with a positive scalar multiple of $v_d$.

\begin{lemma}[Singularity at the origin]\label{lem:germ}
 Almost surely $v_b$ is not represented by an $L^2$ function in any neighborhood of $0$, for every positive rational $b$.
\end{lemma}
\begin{proof}
 Fix rational $b>0$ and let $E_b$ be the event that $v_b$ has an $L^2$ representative on some neighborhood of $0$. For each rational $d>0$, exhaust $(-d,d)$ by compact intervals $K_j$ with $K_j\subset\operatorname{int}K_{j+1}$. In the space of smooth real test functions supported in each $K_j$, choose a countable dense set for the topology of uniform convergence of every derivative. Write $\mathcal T_d$ for the union of these sets. Then
 \[
 E_b=\bigcup_{d\in\mathbb Q_{>0}}\ \bigcup_{M=1}^{\infty}\
       \bigcap_{\phi\in\mathcal T_d}
       \bigl\{|\langle v_b,\phi\rangle|\le M\|\phi\|_{L^2(-d,d)}\bigr\}.
 \]
 An $L^2$ representative gives this bound by Cauchy--Schwarz. Conversely, on each $K_j$ both the distributional pairing and the $L^2$ norm are continuous in the chosen topology. The same bound therefore holds on all of $C_c^\infty(-d,d)$, and extension to $L^2(-d,d)$ and the Riesz representation theorem give a representative there.

 For each fixed test $\phi$, the pairing $\langle v_b,\phi\rangle$ is measurable with respect to the noise on $(0,b)$. Indeed, Fourier inversion of $e^{-ct}v_b$ on any fixed line $\Re z=c>0$ pairs the polynomially bounded function $R_b(c+i\xi)$ with the rapidly decreasing Fourier transform of $e^{ct}\phi(t)$ evaluated at $-\xi$. The countable criterion above thus makes $E_b$ measurable. By the proportionality on $(-d,d)$ proved above, $E_b$ agrees almost surely with $E_{2^{-j}b}$ for each $j$. Consequently it agrees almost surely with $\limsup_{j\to\infty}E_{2^{-j}b}$, a tail event for the independent noise restrictions to $(2^{-j-1}b,2^{-j}b)$. Kolmogorov's zero--one law gives $\PP(E_b)\in\{0,1\}$.

 If the probability were one, cutting $v_b$ off near zero would give $\sqrt a\,R_b(a)\to0$ as $a\to\infty$. Indeed the local $L^2$ part has this property by weak convergence of $\sqrt a\,e^{-at}$ to zero in $L^2(0,\infty)$, and the remaining distribution is supported a positive distance from zero, so its transform is exponentially small up to a polynomial factor. But $\log(\sqrt a R_b(a))$ is a centered nondegenerate real Gaussian for every $a>1$. Thus $\PP(\sqrt a R_b(a)>1)=1/2$, a contradiction even to convergence in probability. Countable intersection proves the result.
\end{proof}

\begin{lemma}[Local oscillation of the inverse distribution]\label{lem:measure}
 Almost surely $v$ is neither a nonnegative nor a nonpositive distribution on any nonempty open subinterval of $(0,\infty)$.
\end{lemma}
\begin{proof}
 Fix rational $b>0$ and a compact interval $K$ of positive length contained in an open interval $I$ with $\overline I\subset(b,2b)$. Condition on the noise below $b$, writing $w=v_b$ and $Z=w+w*U_b$. Let $\phi_\epsilon$ be a nonnegative smooth approximate identity supported in $[-\epsilon,\epsilon]$. For $t\in K$ and $\epsilon<\operatorname{dist}(K,\partial I)$, causality gives $(w*\phi_\epsilon)(t-s)=0$ for $s>t+\epsilon$. In the convolution with $U_b$ only $b<s<2b$ can therefore contribute. Conditional on the lower noise, the mollified value $(Z*\phi_\epsilon)(t)$ is Gaussian with mean $(w*\phi_\epsilon)(t)$ and variance
\[
 \sigma_\epsilon(t)^2=\int_b^{2b}\frac{|(w*\phi_\epsilon)(t-s)|^2}{s}\,ds
 \ge\frac1{2b}\int_{-d}^{d}|(w*\phi_\epsilon)(u)|^2\,du,
\]
where $d>0$ is sufficiently small, independent of $t$. The lower bound tends to infinity as $\epsilon\to0$: otherwise a bounded subsequence would have a weak $L^2(-d,d)$ limit representing $w$ there, in contradiction to Lemma~\ref{lem:germ}.

Write $\ell=|K|$ and $B_\epsilon=\int_K |(Z*\phi_\epsilon)(t)|\,dt$. If $B_\epsilon\le M$, the set on which $|(Z*\phi_\epsilon)(t)|\le 2M/\ell$ has length at least $\ell/2$. By integration of the Gaussian small-ball bound, uniformly in the mean,
\[
 \PP(B_\epsilon\le M\mid w)\le
 \frac{8M}{\ell\sqrt{2\pi}\inf_{t\in K}\sigma_\epsilon(t)}\longrightarrow0.
\]
If $Z$ is a locally finite signed measure on $I$, its total variation on a fixed compact neighborhood of $K$ in $I$ bounds $B_\epsilon$ for all sufficiently small $\epsilon$. For $\epsilon_n=2^{-n}$ and each integer $M\ge1$, Fatou's lemma and the conditional probability estimate give $\PP(B_{\epsilon_n}\le M\text{ eventually}\mid w)=0$. The union of these null events over $M$ contains every realization for which $Z$ is such a measure.

It follows from \eqref{eq:local} and $C_b>0$ that $v$ is almost surely not a signed measure on $I$. A distribution of one sign is a locally finite measure. Taking a countable collection of rational intervals $I$ and rational $b$ with $\overline I\subset(b,2b)$ proves the assertion, since every open subinterval of $(0,\infty)$ contains such an $I$.
\end{proof}

\subsection{Post--Widder inversion and alternating signs}
For the inverse of a transform $V$ with the growth condition used above, the Post--Widder approximants are
\begin{equation}\label{eq:pw}
 P_m v(t)=\frac{(-1)^m}{m!}\left(\frac mt\right)^{m+1}V^{(m)}(m/t),\qquad t>0.
\end{equation}
The classical inversion formula is discussed in \cite{Widder}. We shall use its distributional form: $P_m v\to v$ on $(0,\infty)$. We give the argument for this version.

For $\phi\in C_c^\infty(0,\infty)$ supported in $[\alpha,\beta]$, $0<\alpha<\beta$, the transposed kernel is
\[
 K_m\phi(u)=\frac{m^{m+1}u^m}{m!}\int_\alpha^\beta\phi(t)t^{-m-1}e^{-mu/t}\,dt.
\]
For $u>0$, this equals $\E\phi(u/T_m)$, where $mT_m$ has the gamma distribution with shape $m$ and rate $1$. For every fixed $j<m$,
\[
 (K_m\phi)^{(j)}(u)=\E\{T_m^{-j}\phi^{(j)}(u/T_m)\},\qquad
 \E T_m^{-j}=\frac{m^j\Gamma(m-j)}{\Gamma(m)}\to1.
\]
Since $T_m\to1$ in probability, these derivatives converge uniformly on compact subsets of $(0,\infty)$ to $\phi^{(j)}$. For $0<u\le\alpha/2$ the integrand is nonzero only if $T_m\le1/2$, giving an $O_j(e^{-c_1m})$ bound by Cauchy--Schwarz and the gamma tail estimate. For $u\ge2\beta$, it is nonzero only if $T_m\ge u/\beta$, giving $O_j(e^{-c_2mu/\beta})$ by the upper gamma tail estimate. These estimates follow directly from the gamma moment generating function.

To work with smooth functions on the whole line, use the original integral formula for $u<0$ and multiply by a fixed smooth cutoff $\theta$ equal to one on $u\ge-\alpha/32$ and zero on $u\le-\alpha/16$. On the negative transition interval and up to zero, Stirling's estimate bounds each fixed derivative of $\theta K_m\phi$ by
\[
 O_j\left(m^{O_j(1)}(e^{1+1/16}/16)^m\right).
\]
For example, derivatives of $u^m e^{-mu/t}$ of order $j$ contribute at most a polynomial in $m$ times $(\alpha/16)^{m-j}e^{m/16}$. These estimates imply that for each $c>0$,
\[
 e^{cu}(\theta K_m\phi-\phi)\longrightarrow0
 \quad\text{in the Schwartz space}.
\]
For fixed $c>0$ and $m/\beta>c$, the function $t\mapsto e^{cu}\theta(u)u^m e^{-mu/t}$ is continuous on $[\alpha,\beta]$ with values in the Schwartz space in $u$. The cutoff bounds the negative tail, and on the positive half-line the exponential decay is uniform in $t$, also after any fixed number of $u$-derivatives. Thus integration against $\phi(t)t^{-m-1}$ commutes with the tempered pairing. Differentiating the Laplace transform under that pairing is justified by the same exponential decay in a neighborhood of each $m/t$. We obtain
\[
 \int_0^\infty P_m v(t)\phi(t)\,dt
 =\langle e^{-cu}v,e^{cu}\theta(u)K_m\phi(u)\rangle
 \longrightarrow\langle v,\phi\rangle.
\]
This proves the distributional inversion formula on $(0,\infty)$.

\begin{proof}[Proof of Proposition~\ref{prop:oscillation}]
 Apply \eqref{eq:pw} to $V=R$. Fix $K+1$ disjoint ordered open intervals in $(1/2,1)$. On almost every sample, Lemma~\ref{lem:measure} allows a nonnegative smooth test function in each interval on which $v$ has a prescribed strictly positive or negative pairing, alternating with the intervals. Distributional convergence implies that, for all sufficiently large even $m$, $P_m v$ takes values of these alternating signs at points in the corresponding intervals. The points may depend on the sample. The change $a=m/t$ reverses the ordering and carries $(1/2,1)$ to $(m,2m)$. For even $m$ the factor in \eqref{eq:pw} is positive, so the alternation event on $(m,2m)$ occurs eventually almost surely. It is measurable since continuity allows rational witnesses. Its probability therefore tends to one. For each $m$, the process $r\mapsto R(mr)/R(m)$ has the law of $R(r)$, and its $m$th derivative is $m^mR^{(m)}(mr)/R(m)$, a positive multiple of $R^{(m)}(mr)$. Hence the alternation probability on $(1,2)$ has the same limit.
\end{proof}

\section{The prime-conductor theorem}\label{sec:arithmetic}
\subsection{Arithmetic comparison on logarithmic blocks}
Put $L=\log X$, $y=\exp(L^{3/8})$, $Y=y^2$, and
\begin{equation}\label{eq:mesh}
 a_j=L^{-1/8}4^{-j},\qquad 0\le j<J,\qquad
 J=1+\left\lfloor\frac{\log L}{8\log4}\right\rfloor.
\end{equation}
Thus $L^{-1/4}\le a_j\le L^{-1/8}$, and $a_j\log y\to\infty$ uniformly. We average over the primes $X<p\le2X$, either all of them or those in one fixed odd residue class modulo four, writing $\PP_X$ and $\E_X$ for the associated probability and expectation.

For the arithmetic input we use the Dirichlet generalized Riemann hypothesis (GRH), proved by Alp\"oge working with Claude \cite{Alpoge}; see also Rubinstein's independent verification \cite{Rubinstein}. In the form needed here, the standard explicit formula gives, for every nonprincipal primitive character $\chi$ of conductor $q$,
\begin{equation}\label{eq:grh-psi}
 \psi(T,\chi):=\sum_{n\le T}\Lambda(n)\chi(n)\ll T^{1/2}\log^2(qT),\qquad T\ge2.
\end{equation}
See \cite[Chapter 5]{IK}. We record the consequences of this estimate to make clear the role of GRH in the proof.

\begin{lemma}\label{lem:grh-log}
 Let $\chi$ be a nonprincipal primitive real character of conductor $X<q\le2X$. For $1/2+L^{-1/4}\le\sigma\le1$, uniformly in $\chi$ and $\sigma$,
 \begin{equation}\label{eq:logapprox}
 \log L(\sigma,\chi)=\sum_{2\le n\le Y}\frac{\Lambda(n)\chi(n)}{n^\sigma\log n}e^{-n/y}+o(1).
 \end{equation}
 Here the logarithm is real.
\end{lemma}
\begin{proof}
 By partial summation, \eqref{eq:grh-psi} implies local uniform convergence of the logarithmic Euler series in $\Re s>1/2$. It agrees there with the branch of $\log L(s,\chi)$ defined by the Euler product on $\Re s>1$. In particular $L(\sigma,\chi)>0$ for real $\sigma>1/2$.
 Write $a=\sigma-1/2$ and $B=y^{1/2}$. Partial summation, with \eqref{eq:grh-psi}, bounds the sum of the logarithmic Euler series over any interval $(B,T]$ by
 \[
 \ll B^{-a}\log^2(qB)(1+a^{-3})=o(1).
 \]
 Indeed the boundary terms and the integral are bounded by a constant times $B^{-a}$ multiplied by $\log^2(qB)+\int_0^\infty e^{-av}(\log(qB)+v)^2\,dv$. The factor $B^{-a}$ is at most $\exp(-\tfrac12 L^{1/8})$. The same bound holds after inserting the decreasing weight $e^{-n/y}$ by summation by parts. Below $B$, inserting the weight costs at most $y^{-1}\sum_{n\le B}n^{1/2}\ll y^{-1/4}$, since $\Lambda(n)/\log n\le1$. Truncating the smoothed series at $Y=y^2$ introduces an exponentially small error. This proves \eqref{eq:logapprox}.
\end{proof}

For fixed $r>1$, define
\begin{equation}\label{eq:ratios}
 Z_{p,j}(r)=\log\frac{H_p(1/2+ra_j)}{H_p(1/2+a_j)}.
\end{equation}
Using \eqref{eq:logapprox} gives, uniformly in $j,p$,
\begin{equation}\label{eq:primeapprox}
 Z_{p,j}(r)=-\tfrac12\log r+\sum_{\ell\le Y}\frac{\chi_p(\ell)}{\sqrt\ell}(\ell^{-ra_j}-\ell^{-a_j})e^{-\ell/y}+o(1),
\end{equation}
where $\ell$ runs over primes. The increment of $\log\Gamma$ is $O_r(a_j)$, and the increments from powers of degree at least three tend uniformly to zero by dominated convergence. As $p>Y$ for sufficiently large $X$, all the relevant prime squares have character value one. Removing the smoothing and truncation from their contribution costs $o(1)$: split at $\ell=y^{1/4}$, use $1-e^{-\ell^2/y}\le y^{-1/2}$ below this point and the prime number theorem with $a_j\log y\to\infty$ above it. The resulting sum is
\[
 \tfrac12\sum_{\ell}\frac{\ell^{-2ra_j}-\ell^{-2a_j}}\ell=-\tfrac12\log r+o(1).
\]
Here and below we use partial summation against the prime number theorem, in particular the Mertens estimate $\sum_{\ell\le e^t}1/\ell=\log t+C+o(1)$.

\begin{lemma}[Limit of ratios]\label{lem:ratios}
 For a fixed finite set of distinct real numbers $r>1$, the vectors $(Z_{p,j}(r))_r$ converge in law, uniformly in $j$, to $(\log R(r))_r$, with $R$ given by \eqref{eq:model}. If $|j-k|\to\infty$ as $X\to\infty$, the two vectors for blocks $j,k$ converge jointly to independent copies of that law.
\end{lemma}
\begin{proof}
 For fixed $k$ and a nonsquare integer $n\le Y^k$, write $n=dv^2$ with $d>1$ squarefree. For sufficiently large $X$ we have $Y^k<X<p$, so $(n/p)=(d/p)$. By quadratic reciprocity this is the value at $p$ of the primitive quadratic character attached to $\mathbb Q(\sqrt d)$, whose conductor is at most $4n$. Projection onto either odd residue class modulo four also introduces the twist by $\chi_{-4}$. On the sampled primes the twist is $(-d/p)$, attached to $\mathbb Q(\sqrt{-d})$, so it too is nonprincipal and has conductor at most $16n$. By \eqref{eq:grh-psi}, removal of higher prime powers and partial summation, the sum of either character over $X<p\le2X$ is $O(\sqrt X\log^2(nX))$. Normalizing by the prime family size $\asymp X/L$ gives
 \begin{equation}\label{eq:grh-mean}
 \E_X\chi_p(n)\ll X^{-1/2}L^3\qquad (n\le Y^k,\ n\text{ nonsquare}).
 \end{equation}
 For square $n$ the expectation is one. For any fixed real linear combination of the prime sums in \eqref{eq:primeapprox}, the resulting weights $b_\ell$ satisfy $|b_\ell|\ll\ell^{-1/2}$ and $\sum_{\ell\le Y}|b_\ell|\ll\sqrt Y$. Expanding its $k$th moment and applying \eqref{eq:grh-mean}, we may replace the character values by independent symmetric signs with error $O_k(X^{-1/2}L^3Y^{k/2})=o(1)$.

The independent sums satisfy the Gaussian limit theorem by the elementary characteristic-function expansion: the maximum weight is $O(\max_j a_j)=o(1)$ (use $|\ell^{-ra}-\ell^{-a}|\le(r-1)a\log\ell$), and the total squared weight is bounded by the following covariance computation. To identify the covariance, let $a,b$ be any two mesh scales and $r,s>1$ fixed. The prime number theorem and partial summation yield
\begin{align}\label{eq:cov}
 &\sum_{\ell\le Y}\frac{(\ell^{-ra}-\ell^{-a})(\ell^{-sb}-\ell^{-b})}{\ell}e^{-2\ell/y} \notag\\
 &\hspace{15mm}=\int_0^\infty\frac{(e^{-ra t}-e^{-at})(e^{-sb t}-e^{-bt})}{t}\,dt+o(1)\notag\\
 &\hspace{15mm}=\log\frac{(ra+b)(a+sb)}{(ra+sb)(a+b)}+o(1).
\end{align}
For uniformity of the prime number theorem step, the kernel product $F(t)=(e^{-rat}-e^{-at})(e^{-sbt}-e^{-bt})$ vanishes at zero and infinity and has bounded total variation. In partial summation against $\sum_{\ell\le e^t}1/\ell=\log t+C+o(1)$, the contribution of the remainder for large $t$ is bounded by its supremum times that variation; on a fixed bounded interval both kernels tend uniformly to zero with their derivatives. Smoothing and truncation are harmless by splitting at $\ell=y^{1/2}$ and using $\min(a,b)\log y\to\infty$ in the tail. For $a=b$ the integral in \eqref{eq:cov} is the covariance of the Gaussian part of $\log R(r),\log R(s)$. For $a/b\to0$ or $\infty$ it tends to zero.

Along any sequence for which the variance converges, the uniform subgaussian bound gives convergence of every fixed independent-model moment to the corresponding moment of the centered Gaussian with that limiting variance. Moment determinacy and the preceding moment comparisons give convergence for each linear combination, and hence for the joint vectors. The estimates are uniform, so the single-block conclusion holds along every sequence of indices $j$; for two blocks whose separation tends to infinity the cross-covariances vanish by \eqref{eq:mesh} and \eqref{eq:cov}. This proves both assertions.
\end{proof}

\subsection{From the model to zeros}\label{sec:proof}
To transfer the oscillations of the limiting process to the arithmetic family, we approximate its derivatives by finite differences, thereby reducing the problem to convergence of finite-dimensional distributions.

Fix $K\ge1$. Choose an even order $m$ as in Proposition~\ref{prop:oscillation}, with a strict probability margin above $3/4$. By continuity of $R^{(m)}$, a sufficiently fine fixed finite grid $1<r_1<\cdots<r_n<2$ has probability greater than $3/4$ of containing a subsequence of $K+1$ points with alternating strict signs of $R^{(m)}$. This follows by taking an increasing sequence of finite grids with dense union. Choose $d>0$ so small that the stencil intervals $[r_i,r_i+md]$ are disjoint and contained in $(1,2)$, and define
\begin{equation}\label{eq:diff}
 T_i(V)=d^{-m}\sum_{h=0}^{m}(-1)^{m-h}\binom mh V(r_i+hd).
\end{equation}
As $d\downarrow0$, $T_i(R)\to R^{(m)}(r_i)$ almost surely for all the grid points. Hence $d$ can be chosen so that the same strict probability bound holds for the alternating-sign event for the $T_i(R)$. Fix also a sufficiently small $\lambda>0$ so that the probability $p_0$ of such an alternating subsequence with all absolute values greater than $\lambda$ still exceeds $3/4$.

The event just defined is a continuity set for the joint law of the logarithms of $R$ at the stencil points. Indeed their Gaussian covariance matrix is nonsingular: the distinct kernels $(e^{-ut}-e^{-t})/\sqrt t$, $u>1$, are linearly independent in $L^2(0,\infty)$. Each $T_i(R)$ is a nontrivial linear combination of exponentials of these Gaussian coordinates. By conditioning on all but one coordinate with nonzero coefficient, its distribution has no atoms. The boundary of the event is contained in the union of the level sets $T_i(R)=\pm\lambda$.

For each block $j$ set
\[
 V_{p,j}(r)=\frac{H_p(1/2+a_jr)}{H_p(1/2+a_j)}
\]
for every $p$ in the family. Call a block good if the values $T_i(V_{p,j})$ have an alternating subsequence of length $K+1$ with absolute values greater than $\lambda$, and denote its indicator by $I_j(p)$. All choices of $m,n,r_i,d,\lambda$ are fixed before $X\to\infty$.

By Lemma~\ref{lem:ratios} and the continuity-set property,
\[
 \E_X I_j=p_0+o(1)\quad\text{uniformly in }j,
 \qquad \operatorname{Cov}_X(I_j,I_k)=o(1)\quad\text{if }|j-k|\to\infty.
\]
The second assertion holds along every sequence of such pairs. To compute the variance of $J^{-1}\sum_j I_j$, split the pairs into $|j-k|\le\sqrt J$, contributing $O(J^{-1/2})$, and the remaining pairs, whose covariances are uniformly $o(1)$. Thus the variance tends to zero, and the proportion of good blocks tends in probability to $p_0$. In particular more than half the blocks are good with probability $1-o(1)$.

For a prime $p$ the denominator of $V_{p,j}$ is positive. The mean-value theorem for finite differences gives for each $i$ a point $\xi_i\in[r_i,r_i+md]$ at which
\[
 T_i(V_{p,j})=\frac{a_j^m H_p^{(m)}(1/2+a_j\xi_i)}{H_p(1/2+a_j)}.
\]
Thus each good block provides at least $K$ distinct zeros of $H_p^{(m)}$ in $(1/2+a_j,1/2+2a_j)$, by the intermediate value theorem. These intervals are pairwise disjoint by \eqref{eq:mesh}, and lie in $(1/2,1)$ for sufficiently large $X$. Equation~\eqref{eq:variationbound} now gives, with probability $1-o(1)$,
\[
 N_p^{\mathrm{sc}}\ge\tfrac12 KJ
 =\left(\frac{K}{16\log4}+o(1)\right)\log\log X.
\]
Since $\log\log p=\log\log X+o(1)$ uniformly on the dyadic family, any prescribed constant $A$ is obtained by taking $K>16A\log4$. The same reasoning applies to each odd residue class modulo four.

Summation over dyadic intervals proves the exceptional-set bound up to $X$: intervals with lower endpoint tending to infinity have arbitrarily small relative exceptional counts, and the finitely many earlier intervals are negligible. The following elementary diagonal argument also applies to the discriminant family below. Index the family by primes $p$ or by signed fundamental discriminants $D$, with $q=p$ or $q=|D|$, respectively. If for each $k\ge1$ the set $E_k$ of family members with $N^{\mathrm{sc}}<k\log\log q$ has relative density zero, choose increasing thresholds $X_k\to\infty$ so that the relative proportion of $E_k$ up to $X$ is at most $1/k$ whenever $X\ge X_k$. Delete the members of $E_k$ with $X_k\le q<X_{k+1}$. For $X\in[X_k,X_{k+1})$, all deleted members with $q\le X$ lie in $E_k$ by nesting, so their relative proportion is at most $1/k$. On the complement the ratio tends to infinity. Applying this with $q=p$ completes the proof of Theorem~\ref{thm:prime}.

\section{Extension to fundamental discriminants}\label{sec:general}
We now use $\PP_X$ and $\E_X$ for the uniform probability and expectation over all fundamental discriminants with $X<|D|\le2X$, retaining the parameters \eqref{eq:mesh}. The Mellin identity and Lemma~\ref{lem:variation} hold with $p,\chi_p,f_p,H_p$ replaced by $q=|D|,\chi_D,f_D,H_D=\Gamma L(\cdot,\chi_D)$, respectively: their proofs use only periodicity and the vanishing of the character sum over a period. In particular \eqref{eq:variationbound} holds with $D$ in place of $p$.

The approximation \eqref{eq:logapprox} holds for every such $\chi_D$. In the analogue of \eqref{eq:primeapprox}, the prime-square term now omits the primes dividing $D$. This changes the increment by at most
\[
 O_r\left(a_j\sum_{\ell\mid D}\frac{\log\ell}{\ell}\right)=O_r(a_j\log\log(3q))=o(1).
\]
The bound for the sum follows by splitting at $\log(3q)$, applying the prime number theorem to the smaller primes and using $\sum_{\ell\mid D}\log\ell\le\log q$ for the others. Thus \eqref{eq:primeapprox} holds with $D$ in place of $p$, with the same drift.

The appropriate orthogonality relation in this family follows from \cite[Lemma 3.1]{KLM}:
\[
 \E_X\chi_D(n)=
 \begin{cases}
 O(X^{-1/2}n^{1/4}\log(2n)),&n\text{ nonsquare},\\
 \displaystyle\prod_{\ell\mid v}\frac{\ell}{\ell+1}+O(X^{-1/2}\tau(v)),&n=v^2.
 \end{cases}
\]
Consequently every fixed moment of a real linear combination of the prime sums agrees, up to $o(1)$, with the independent-variable model in which $\chi_D(\ell)$ is replaced by $\eta_\ell$ taking values $0,1,-1$ with probabilities $1/(\ell+1),\ell/(2(\ell+1)),\ell/(2(\ell+1))$. For a fixed moment of order $k$, the total absolute coefficient is $O_k(Y^{k/2})$ and the product of the primes is at most $Y^k$, so the total error is $O_k(X^{-1/2}Y^{3k/4}\log(2Y))=o(1)$ (in the square case $\tau(v)\ll_k1$).

The only change in the covariance computation \eqref{eq:cov} is the additional factor $\ell/(\ell+1)$ in the summand, which makes an $o(1)$ difference by dominated convergence. The maximum weight and all fixed moments satisfy the same estimates as before. The Gaussian limit, and the joint limit for separated blocks, are therefore precisely those of Lemma~\ref{lem:ratios}. The block argument of Section~\ref{sec:proof} now applies verbatim, with the conductor $q$ in place of $p$, to prove \eqref{eq:main}. The dyadic summation and diagonal argument conclude the proof of Theorem~\ref{thm:main}.

\section{An alternative using classical estimates}\label{sec:classical}
For completeness we show that neither theorem requires Dirichlet GRH. Only \eqref{eq:logapprox} and the prime-family moment comparison \eqref{eq:grh-mean} need to be replaced.

For the logarithmic approximation we use \cite[Lemma 4.2]{KLM}, a consequence of zero-density estimates for quadratic $L$-functions. For $x$ large, $1/2+(\log\log x)^2/\log x\le\sigma\le1$ and $(\log |D|)^{12/(\sigma-1/2)}\le y\le |D|$, this gives the smoothed series in \eqref{eq:logapprox} with error $O(1/\log |D|)$ before truncation, except for $O(x^{1-(\sigma-1/2)/5})$ fundamental discriminants of absolute value at most $x$. Take $x=2X$ and the parameters \eqref{eq:mesh}; the inequalities on $y$ hold for sufficiently large $X$. The exceptional count at any of our sample points is $O(X\exp(-c L^{3/4}))$ with an absolute $c>0$. Since the finite stencil is fixed, the evaluation points $s=1/2+a_j(r_i+hd)$ and the normalizing points $s=1/2+a_j$ together number $O(J)$. The union of the exceptional sets has size $O(JX\exp(-c L^{3/4}))$. Its relative size is $O(JL\exp(-c L^{3/4}))=o(1)$ even among primes in a single odd residue class modulo four. At each retained node $L(s,\chi_D)$ is real and nonzero. Its logarithm furnished by the approximation has imaginary part $O(1/\log|D|)$, since the smoothed sum is real. This imaginary part belongs to $\pi\mathbb Z$, so it is zero for large $X$. Thus $L(s,\chi_D)>0$ at every retained node, and \eqref{eq:primeapprox} follows there.

We take moments of the prime sums over the original arithmetic family. Extend the vectors of sampled log ratios arbitrarily on the common exceptional set. The uniform approximation on its complement shows that the difference between a log-ratio vector and its prime-sum approximation tends to zero in probability, for both single blocks and pairs of blocks. Setting the good-block indicators to zero on the exceptional set changes their single and joint event probabilities by at most its relative size. On the retained set the normalizing value is positive, as required in the finite-difference argument.

For prime conductors, the classical zero-free region and Landau--Page theorem (see \cite[Chapter 5]{IK}), together with the explicit formula, give
\[
 \sum_{X<p\le2X}\xi(p)\ll X\exp(-c\sqrt L)
\]
for primitive nonprincipal characters $\xi$ of conductor at most $\exp(\sqrt L)$, with at most one exceptional real primitive character. To recall the estimate, truncate the explicit formula at a suitable height comparable to $\exp(\sqrt L)$. The zero-free region and the Landau--Page bound place all relevant zeros of each nonexceptional character to the left of $1-c'/\sqrt L$. For $X\le u\le2X$ the contribution of a zero $\rho$ of height $|\Im\rho|<1$ to the dyadic difference is bounded using $(u^\rho-X^\rho)/\rho=\int_X^u v^{\rho-1}\,dv\ll X^{\Re\rho}$. The zero count, the truncation error and partial summation give the displayed bound after absorbing fixed powers of $L$ into the exponential. If an exceptional zero occurs, its character must have an odd conductor prime divisor for sufficiently large $X$, since the primitive real characters supported on $2$ form a fixed finite set and their real zeros are bounded away from $1$. Omit one such prime from the sums in \eqref{eq:primeapprox} if it occurs among the indexed primes. This costs $O_r(a_j)=o(1)$, uniformly. By quadratic reciprocity the primitive character induced by $(n/\cdot)$ for a nonsquare product of at most $k$ retained primes, and its possible twist modulo four, have conductor at most $16Y^k<\exp(\sqrt L)$; their odd conductor prime divisors divide $n$. Hence neither can be exceptional. Normalizing the prime-sum estimate yields $\E_X\chi_p(n)\ll\exp(-c''\sqrt L)$ for such nonsquare products. The square means are unchanged. The error in any fixed moment is consequently $O_k(Y^{k/2}\exp(-c''\sqrt L))=o(1)$. Omitting the single prime has negligible effect on the covariance and on the limiting independent-sign model. For the full discriminant family, the elementary orthogonality relation used in Section~\ref{sec:general} already supplies the required moments. Thus the same Gaussian comparison and block-counting proof establishes both theorems using only the classical estimates.

The typical number of sign-changing zeros thus exceeds every fixed multiple of the doubly logarithmic scale, both for fundamental discriminants and for prime conductors. This disproves the upper bound in the Baker--Montgomery conjecture for Fekete polynomials as formulated in \cite[Conjecture~1.1]{KLM}, and contradicts the prime-conductor prediction in \cite[p.~866]{CGPS}. The determination of the true asymptotic order remains open.

\end{document}